\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage{fancyhdr}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,microtype,enumitem}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{263E3A}
\definecolor{wine}{HTML}{713444}
\usepackage[colorlinks=true,linkcolor=wine,citecolor=ink,urlcolor=ink,pdftitle={Why Eighteen?},pdfauthor={Nathan Strech}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\half}{\tfrac12}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\cH}{\mathcal H}
\newcommand{\cD}{\mathcal D}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist{itemsep=2pt,topsep=3pt}
\title{\vspace{-1.6cm}\color{ink}\textbf{Why Eighteen?}\\[4pt]\large Real reflection zeros in closed channels of extremal Kerr--Newman black holes}
\author{Nathan Strech\\[2pt]\small ORCID \href{https://orcid.org/0009-0002-9371-1815}{0009-0002-9371-1815}\quad\textperiodcentered\quad \href{https://nstre.ch/map}{nstre.ch/map}}
\date{\small 1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
\noindent
A partial wave scattered by a black hole is called silent if its reflected amplitude vanishes at a real frequency. For a massless charged scalar field on an exactly extremal Kerr--Newman hole, an integral transform turns silence into a problem of trapped waves. A frequency is silent if and only if zero is an eigenvalue of an explicit self-adjoint operator on the half-line. Near the threshold of superradiance a channel either carries an infinite sequence of silent frequencies or it does not. In the second case we call it closed. Then the silent frequencies are finite in number, and the number is even if they are counted with multiplicity. We show with computer assistance that no closed channel with azimuthal number $m\le17$ is ever silent. For every $m\ge18$ there are an extremal hole and a field charge for which a closed channel has at least two silent frequencies. In one example with $m=18$ there are exactly two. An oscillator estimate places the transition near 17. In an auxiliary comparison problem with a continuous azimuthal parameter we enclose the transition between $17.04375$ and $17.04376$. This comparison helps explain the integer threshold. In the physical example even nearby nonzero reflected fluxes are extremely small.
\end{abstract}

\paragraph{Research method and review status.}
Nathan Strech directed the inquiry and asked two AI systems to challenge and reproduce each other's work. Anthropic's Claude found the first pair in a search. OpenAI's ChatGPT proposed the trapped-wave operator, the exclusion through 17, the all-$m$ trial and the exact count at 18, and corrected an early exclusion program. Claude supplied Proposition~\ref{prop:one}, the oscillator estimate, separate interval checks and the initial manuscript. OpenAI's Codex (GPT-6) revised the arguments, corrected a shared numerical precision error and the dip estimator, added a Laguerre calculation and enclosed the comparison transition and the two frequencies. Claude then proved these enclosures again by a different method. The systems shared formulas and some inputs. Full human verification and external peer review remain outstanding.

\section{Introduction}
A black hole sends back part of almost every wave. Zero reflection at a real frequency is in general two real conditions, and a frequency is one real parameter. On an extremal Kerr--Newman hole the massless wave equation has an additional symmetry, an inversion that exchanges the horizon and infinity \cite{CT,CPS,CDL}. It reduces the two conditions to one (Proposition~\ref{prop:one}). So silent frequencies can occur on a fixed hole for a fixed field, and we can ask where.

Units are $G=c=\hbar=k_B=1$ and the hole has mass 1. Let $a\ge0$ be its spin parameter and $Q$ its charge, $a^2+Q^2=1$. The field is massless, has charge $q$ and depends on time as $\e^{-\ii\omega t}$ with $\omega>0$. A \emph{channel} is a choice of $a$, $qQ$ and angular indices $\ell\ge|m|$. Let
\begin{equation}\label{thr}
 \omega_0=\max(0,\,m\Omega_H+q\Phi_H),\qquad \Omega_H=\frac a{1+a^2},\quad \Phi_H=\frac Q{1+a^2} .
\end{equation}
For $0<\omega<m\Omega_H+q\Phi_H$ the hole amplifies the wave, so there is no silence. At equality the usual oscillatory horizon normalization degenerates. We exclude that value. So we always take $\omega>\omega_0$. Let $k(a\omega)^2-\frac14$ be the separation constant of the angular equation, see \eqref{ang}. The channel is \emph{open} if
\begin{equation}\label{open}
 |2\omega_0-qQ|>k(a\omega_0)
\end{equation}
and \emph{closed} otherwise. For related oscillatory regimes in Kerr scattering see \cite{TP,BHSS}. We derive the criterion used here in Section~\ref{sec:trap}. An open channel has infinitely many silent frequencies, which accumulate at $\omega_0$ (Proposition~\ref{prop:oc}). This can happen for every $\ell$, for instance with $m=0$ and $qQ<-(\ell+\half)$, since then $\omega_0=0$. The term \emph{closed} refers to absence of threshold accumulation. Individual zeros in an open channel can also be isolated in the topological sense. The question of this paper is whether there are silent frequencies without such a sequence.

\begin{theorem}[Trapped waves]\label{thm:trap}
Put $K=(1+a^2)\omega-am-qQ$, $L=2\omega-qQ$ and $P=2\sqrt{\omega K}$, and let $\omega>\omega_0$. The channel is silent at $\omega$ if and only if zero is an eigenvalue of
\begin{equation}\label{H}
 \cH h=-\bigl[t(t+P)h'\bigr]'+\Bigl(k^2-\tfrac14+Pt-\frac{L^2t}{t+P}\Bigr)h,\qquad 0<t<\infty ,
\end{equation}
on $L^2(0,\infty)$ with the regular solution at $t=0$.
\end{theorem}

\begin{theorem}[Seventeen and eighteen]\label{thm:main}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A closed channel with $m\le17$ has no silent frequency. This includes all $\ell\ge|m|$ and all $m\le0$.
\item For every integer $m\ge18$ the channel $\ell=m$, $a=\frac{1999}{2000}$, $qQ=-(m+\frac9{20})$ is closed and has at least two silent frequencies.
\item For $m=18$ the channel in \textup{(b)} has exactly two, in $0.452<\omega/18<0.453$ and $0.750<\omega/18<0.751$.
\end{enumerate}
\end{theorem}
Parts (a) and (c) are computer-assisted. The analysis reduces them to finitely many inequalities, which are checked in ball arithmetic and in exact rational arithmetic. Part (b) needs one polynomial identity.

\paragraph{Scope.} The field is a linear test field without spin or mass, and the hole is exactly extremal. This matters. On a hole with two separate horizons a massless wave is never silent \cite[Cor.~6.1]{T}. So the silent frequencies of this paper disappear when the hole is heated. In (b) the coupling $qQ$ changes with $m$. We do not claim that a fixed field on a fixed hole has silent frequencies for every $m\ge18$. The two conditions ``closed'' and ``exactly extremal'' belong to every statement about the number 18. At $m=18$ all our sampled reflected fractions on $0.44\le\omega/18\le1$ are below $10^{-170}$ (Section~\ref{sec:num}). The exact zeros are a mathematical distinction.

\section{One real condition}\label{sec:one}
\subsection{The radial equation}
Write $c=a\omega$ and $u=\cos\theta$. Let $k^2$ be the eigenvalue with index $\ell-|m|$, counted from zero, of
\begin{equation}\label{ang}
 -\partial_u(1-u^2)\partial_u+\frac{m^2}{1-u^2}-2mc+c^2(1-u^2)+\tfrac14 ,
\end{equation}
regular at both poles. With $r=1+x$ the separated radial equation is
\[
 (x^2R')'+\Bigl[\frac{(K+Lx+\omega x^2)^2}{x^2}-k^2+\tfrac14\Bigr]R=0 ,\qquad x>0 .
\]
For $\omega>\omega_0$ we have $K>0$. Put $x=z\sqrt{K/\omega}$, $y=\sqrt x\,R$ and $D=z\,\partial_z$. Then
\begin{equation}\label{rad}
 D^2y+\Bigl[\bigl(L+\tfrac P2(z+z^{-1})\bigr)^2-k^2\Bigr]y=0 .
\end{equation}
We take $\log z=\ln|z|+\ii\arg z$, with $-\pi\le\arg z\le0$ for lower continuations. Equation~\eqref{rad} does not change under $z\mapsto1/z$. That is the inversion of Couch and Torrence \cite{CT} in the form for a charged field on an extremal Kerr--Newman hole \cite[(4.16), (4.17)]{CDL}.

Waves that fall inward have the phase $-(L\ln z+\frac P2(z-\frac1z))$ at both ends. So $y$ is purely incoming at infinity, or purely ingoing at the horizon, if
\begin{equation}\label{bc}
 y\sim\mathrm{const}\cdot z^{-1/2-\ii L}\e^{-\ii Pz/2}\ (z\to\infty),\qquad
 y\sim\mathrm{const}\cdot z^{1/2-\ii L}\e^{\ii P/(2z)}\ (z\to0).
\end{equation}
The channel is silent at $\omega$ if a nonzero solution satisfies both.

\begin{lemma}\label{lem:lower}
There is a unique solution $y_\infty=z^{-1/2-\ii L}\e^{-\ii Pz/2}F(z)$ of \eqref{rad} with $F\to1$ as $z\to+\infty$. It continues analytically to $-\pi\le\arg z\le0$, and there $F=1+O(1/z)$ for $|z|\to\infty$, uniformly up to both edges.
\end{lemma}
\begin{proof}
The equation for $F$ is $F''-(\ii P+2\ii L/z)F'+UF=0$ with $U=O(z^{-2})$. With $W=\e^{-\ii Pz}z^{-2\ii L}$ it reads $(WF')'=-WUF$, and
\[
 \Bigl|\frac{W(z-\ii v)}{W(z)}\Bigr|\le\e^{2\pi|L|-Pv},\qquad |z-\ii v|^2\ge|z|^2+v^2\qquad(\im z\le0,\ v\ge0).
\]
Integrate downward from $z$, first for $F'$ and then for $F-1$. On bounded functions this gives operators of norm $O(|z|^{-2})$ and $O(|z|^{-1})$. So for large $|z|$ there is a unique fixed point, analytic inside and continuous up to the edges. In particular $F'=O(|z|^{-2})$. On the positive axis this solution and its conjugate have nonzero Wronskian by their leading terms, so the prescribed asymptotic also ensures uniqueness there. The estimates are locally uniform for real frequencies with $P>0$. This is the argument of \cite[Lemma~3.1]{T}. The equation has no other singular point than $0$ and $\infty$, so the solution continues to the whole region.
\end{proof}

Since \eqref{rad} is real and invariant under inversion, $\tilde y(z)=\overline{y(1/\bar z)}$ is a solution whenever $y$ is. The map $z\mapsto1/\bar z$ preserves the lower half-plane, and it fixes the entire lower unit semicircle. We use $z=-\ii$ or the limiting point $z=-1$ on the lower edge. The solution $y_0:=\tilde y_\infty$ behaves like $z^{1/2-\ii L}\e^{\ii P/(2z)}$ at $z=0$. So it is purely ingoing at the horizon.

\begin{proposition}\label{prop:one}
Let $\delta(\omega)=\frac2P\re\bigl(\bar y_\infty\,Dy_\infty\bigr)$ at $z=-\ii$. This is a real number, and the reflected fraction of the incoming flux is
\begin{equation}\label{Rdelta}
 \mathcal R=\frac{\delta^2}{1+\delta^2}.
\end{equation}
In particular the channel is silent at $\omega$ if and only if $\delta(\omega)=0$.
\end{proposition}
\begin{proof}
On $z>0$ write $y_0=\alpha y_\infty+\beta\bar y_\infty$. The second term is outgoing at infinity. The flux $\im(\bar y\,Dy)$ is constant and equals $-P/2$ for $y_0$ and $y_\infty$, and $+P/2$ for $\bar y_\infty$. So $|\alpha|^2-|\beta|^2=1$ and $\mathcal R=|\beta/\alpha|^2=|\beta|^2/(1+|\beta|^2)$. The Wronskian $w=y_\infty Dy_0-y_0Dy_\infty$ is constant. For large $z>0$ it is $\beta(y_\infty D\bar y_\infty-\bar y_\infty Dy_\infty)=\ii P\beta$. At $z=-\ii$ we have $y_0=\overline{y_\infty}$ and $Dy_0=-\overline{Dy_\infty}$, so $w=-2\re(\bar y_\infty Dy_\infty)=-P\delta$. Hence $\beta=\ii\delta$. The calculation works at every point of the semicircle, including $-1$ by continuity from below.
\end{proof}
Each sign change of the real continuous function $\delta$ is an exact zero of the reflection. This also gives a direct numerical test, which does not use Theorem~\ref{thm:trap}.

\section{The trapped wave}\label{sec:trap}
\subsection{Proof of Theorem~\ref{thm:trap}}
Let $y=z^{1/2-\ii L}\exp\bigl[-\tfrac{\ii P}2(z-\tfrac1z)\bigr]f(z)$. Then \eqref{rad} becomes
\begin{equation}\label{feq}
 z^2f''+\bigl[(2-2\ii L)z-\ii P(z^2+1)\bigr]f'+\bigl(\tfrac14-\ii L-k^2-\ii Pz\bigr)f=0 .
\end{equation}
For $f(z)=\int_0^\infty\e^{-\ii zt}g(t)\dd t$ multiplication by $z$ corresponds to $-\ii\partial_t$ and $\partial_z$ to multiplication by $-\ii t$. So \eqref{feq} corresponds to
\begin{equation}\label{geq}
 \bigl[t(t+P)g'\bigr]'+2\ii Ltg'+\bigl(\tfrac14+\ii L-k^2-Pt\bigr)g=0 .
\end{equation}
With $g=(t+P)^{-\ii L}h$ this is $\cH h=0$. All imaginary terms cancel.

\emph{From a silent wave to a trapped wave.} Let $y_\infty=\gamma y_0$ with a constant $\gamma\ne0$. This identity continues to the lower half-plane. By Lemma~\ref{lem:lower}, $f=z^{-1}\e^{-\ii P/(2z)}F(z)=O(1/|z|)$ for large $|z|$. For small $|z|$ the formula for $y_0$ gives $f=\gamma\,\e^{\ii Pz/2}\,\overline{F(1/\bar z)}=O(1)$. So $f$ is analytic in the lower half-plane, continuous up to $\mathbb R\setminus\{0\}$ and bounded by $\mathrm{const}/(1+|z|)$. In particular $\sup_{v>0}\int_\mathbb R|f(u-\ii v)|^2\dd u<\infty$. The half-plane Paley--Wiener representation gives $f(z)=\int_0^\infty\e^{-\ii zt}g(t)\dd t$ with $g\in L^2(0,\infty)$, $g\neq0$.

To see the support directly, use the convention $\widehat g(u)=\int\e^{-\ii ut}g(t)\dd t$. If $g_v$ is the inverse transform of $f(u-\ii v)$, the Cauchy--Riemann equations give $\partial_v g_v=-t g_v$ distributionally. On bounded $t$-intervals we have $g_v=\e^{-vt}g$ by the $L^2$ boundary limit at $v=0$ (dominated convergence). Plancherel and the uniform norm bound force $g=0$ on $t<0$. This proves the representation, with absolute convergence for $v>0$.

Extend $g$ by zero to $t<0$. Equation \eqref{feq} holds on each line $\im z=-\epsilon$. On such a line $\partial_z=\partial_u$. Multiplication by $(u-\ii\epsilon)^j$ and differentiation pass to the boundary in tempered distributions by testing against Schwartz functions and using the $L^2$ convergence. Thus \eqref{feq} holds on $\mathbb R$ in this sense. So \eqref{geq} holds for the extended $g$ on all of $\mathbb R$. On $t>0$ it is an ordinary differential equation with a double exponent 0 at $t=0$, so Frobenius expansion gives $g=b_0\ln t+b_1+O(t|\ln t|)$ and $tg'=b_0+O(t|\ln t|)$ on the right. For the extension, $tg'=(tg)'-g$ has no point mass since $tg\to0$. Thus if $b_0\ne0$, then $t(t+P)g'$ jumps from $0$ to $Pb_0$ at $t=0$, and $[t(t+P)g']'$ contains the term $Pb_0$ times the Dirac measure at $0$. No other term of \eqref{geq} can cancel it, because $tg'=(tg)'-g$ is a locally integrable function. So $b_0=0$, and $h$ is regular at 0. It is square-integrable, since $|h|=|g|$. So $\cH h=0$.

\emph{From a trapped wave to a silent wave.} Let $\cH h=0$ with $h\ne0$ regular at 0 and square-integrable. Set $s=2\sqrt{Pt}$ and $h(t)=s^{-3/2}v(s)$. At infinity $v''-v=O(s^{-2})v+O(s^{-3})v'$. In the eigenbasis of the constant first-order system, factor out $\e^{-s}$, integrate the constant component from infinity with limit one and the growing component backwards with kernel $\e^{-2(r-s)}$ for $r\ge s$. The perturbation has arbitrarily small integral on a far tail, giving a contraction and the decaying solution. Reduction of order gives the growing one. The resulting basis for $h$ has asymptotics proportional to $t^{-3/4}\e^{\pm2\sqrt{Pt}}$. Square integrability selects decay, so $h$ and its derivatives decay faster than any power. Put $g=(t+P)^{-\ii L}h$. Since $t(t+P)g'\to0$ at $t=0$, the extended $g$ satisfies \eqref{geq} on $\mathbb R$ without a term at $0$. So $f=\int_0^\infty\e^{-\ii zt}g\dd t$ is smooth on $\mathbb R$ and satisfies \eqref{feq}. Let $y$ be the corresponding solution of \eqref{rad} on $z>0$. At infinity $f=g(0)/(\ii z)+O(z^{-2})$ with $g(0)\ne0$. An outgoing part of $y$ would add an oscillating term of order $1/z$ to $f$, so $y$ is purely incoming. At $z=0$ the function $f$ has a limit. An outgoing part would add a leading factor proportional to $z^{2\ii L}\e^{-\ii P/z}$ of unit modulus with no limit. Thus $y$ is purely ingoing at the horizon. Hence the channel is silent.\qed

\subsection{Levels}
The form of $\cH$ is
\[
 \mathfrak h[h]=\int_0^\infty\Bigl(t(t+P)|h'|^2+\Bigl(k^2-\tfrac14+Pt-\frac{L^2t}{t+P}\Bigr)|h|^2\Bigr)\dd t
\]
on $\cD=\{h\in L^2\cap AC_{\rm loc}:\int_0^\infty(t(t+P)|h'|^2+t|h|^2)\dd t<\infty\}$. This space does not depend on $P>0$ and excludes logarithms at $0$. After a constant shift the form norm is equivalent to this weighted norm plus the $L^2$ norm, giving a closed form and its Friedrichs operator. For compactness at zero put $t=r^2$. The bounds there control the radial $H^1$ norm on a disk, where Rellich compactness applies. The $t|h|^2$ term controls the far tail and ordinary local compactness handles the rest. So $\cH$ has discrete levels $E_0<E_1<\dots$. The regular condition selects one solution, giving simplicity. Local analytic dependence follows from the simple angular eigenvalue and common-domain analytic forms for $P>0$. On any compact frequency interval inside this range the forms bound a fixed one below up to a positive factor and an additive norm term. Min--max then places all but finitely many levels uniformly above zero. With $x=t/P$ and after division by $P$,
\begin{equation}\label{qx}
 \mathfrak h[h]/P=\int_0^\infty\Bigl(x(1+x)|h_x|^2+\bigl(k^2-\tfrac14+V(x)\bigr)|h|^2\Bigr)\dd x,\qquad V(x)=P^2x-\frac{L^2x}{1+x} .
\end{equation}
The last term is a well. We need a simple lower bound. Hardy's inequality is $\int x^2|h_x|^2\ge\frac14\int|h|^2$, and $V\ge-(|L|-P)_+^2$. So the form is positive unless
\begin{equation}\label{need}
 |L|>P+k .
\end{equation}

\begin{proposition}\label{prop:oc}
\begin{enumerate}[label=\textup{(\roman*)}]
\item An open channel has infinitely many silent frequencies. They accumulate at $\omega_0$ and nowhere else.
\item In a closed channel all levels are positive near $\omega_0$ and for large $\omega$. The set of silent frequencies is finite. The sum of their multiplicities, as zeros of the levels $E_j(\omega)$, is even.
\end{enumerate}
\end{proposition}
\begin{proof}
For large $\omega$ condition \eqref{need} fails in every channel. If $a>0$, then $P/\omega\to2\sqrt{1+a^2}>2=\lim L/\omega$. If $a=0$, then $L^2-P^2=(qQ)^2$ and $|L|-P\to0$.

(i) Let $\omega\to\omega_0$. Then $P\to0$ and $L^2-k^2$ has a positive limit $\nu^2$. Write $s=\ln t$, $h=t^{-1/2}\psi(s)$ with $\psi$ compactly supported in $RP<t<1/(RP)$. Then $\|h\|_2=\|\psi\|_2$ and the form equals
\[
 \int\bigl(|\psi'|^2+(k^2-L^2)|\psi|^2\bigr)\dd s+
 \int\left(\frac{P}{t}|\psi'-\psi/2|^2+
 \left(Pt+\frac{L^2P}{t+P}\right)|\psi|^2\right)\dd s .
\]
The second integral is bounded by $C R^{-1}(\|\psi'\|_2^2+\|\psi\|_2^2)$ uniformly near the threshold. Choose first a long smooth bump of derivative quotient below $\nu^2/4$, then $R$ large and $P$ small. Disjoint translates give a negative subspace of arbitrarily large dimension since the support interval in $s$ has length $2\ln(1/P)-2\ln R$. For each $j$ the level $E_j$ is negative near $\omega_0$ and positive for large $\omega$, so it has a zero. Since the levels are simple, different levels have no common zero. On $[\omega_0+\epsilon,\infty)$ only finitely many levels reach zero, and each is analytic, which proves the last statement.

(ii) Let $L_0,k_0$ be the limits at $\omega_0$. If $|L_0|<k_0$, then \eqref{need} fails near $\omega_0$. Let $|L_0|=k_0$. Then $|L|-k=O(\omega-\omega_0)$. If $P^2$ has a simple zero at $\omega_0$, then $P$ is of order $\sqrt{\omega-\omega_0}$ and \eqref{need} fails again. The zero is double only if $\omega_0=0$ and $qQ=-am$. But then $|L_0|=a|m|<\ell+\half=k_0$. So no level vanishes near the two ends. The levels are analytic and only finitely many reach zero, so the set is finite. Each level starts and ends positive.
\end{proof}
This explains the pairs. In a closed channel a level that goes below zero must come back, and each passage is a silent frequency.

\section{No pair through seventeen}\label{sec:seventeen}
We prove Theorem~\ref{thm:main}(a). Write $B=-qQ$, so that $L=2\omega+B$ and $K=(1+a^2)\omega-am+B$. Let the channel be closed. We show that the form is positive for every $\omega>\omega_0$. First we need two facts about the angular eigenvalue. For a normalized $S$ the quadratic form of \eqref{ang} is the squared norm of the triple with components $\sqrt{1-u^2}\,S'$, $(m(1-u^2)^{-1/2}-c(1-u^2)^{1/2})S$ and $\half S$. It is affine in $c$ inside the norm, so by the min--max principle
\begin{equation}\label{lip}
 |k(c)-k(c')|\le|c-c'|,\qquad k(c)\ge\ell+\half-c .
\end{equation}
Also $k_{\ell m}\ge k_{mm}$ for $\ell\ge m\ge0$.

If $a=0$, then $\omega_0=\max(0,-B)$, $|L_0|=|B|\le k=\ell+\half$ and $|L|-P=B^2/(|L|+P)\le |B|$. So \eqref{need} fails. Let $a>0$ from now on.

\subsection{Case I: \texorpdfstring{$B\le am$}{B <= am}}
Here $\omega_0=(am-B)/(1+a^2)\ge0$. Put $\rho=\omega_0/\omega\in[0,1)$. Then $L=L_0+2(\omega-\omega_0)$ and $P=2\omega\sqrt{(1+a^2)(1-\rho)}$.

If $L<0$, then $|L|<|L_0|\le k_0$. Moreover $am=B+(1+a^2)\omega_0<-(1-a^2)\omega_0\le0$, so $m<0$ and $k$ increases with $c$. So \eqref{need} fails.

Let $L\ge0$. By \eqref{lip} and $|L_0|\le k_0$ we have $L-k\le(2+a)\omega(1-\rho)$. So \eqref{need} requires
\begin{equation}\label{rho}
 1-\rho>\frac{4(1+a^2)}{(2+a)^2},\qquad\text{and then}\qquad P>\frac{4(1+a^2)}{a(2+a)}\,c\ge\tfrac83c .
\end{equation}
The last expression decreases with $a$ on $(0,1]$. Let $A=L-P$ and $w=\sqrt{(1+a^2)(1-\rho)}$. Completing the square gives
\[
 A=a(m-c)+\frac ca(w-1)^2=a\Bigl[m-c+c\Bigl(\frac{w-1}a\Bigr)^2\Bigr].
\]
By \eqref{rho}, $w$ lies between $2(1+a^2)/(2+a)$ and $\sqrt{1+a^2}$, so $|w-1|/a$ is at most the larger of $|2a-1|/(2+a)$ and $a/(1+\sqrt{1+a^2})$. For $a\ge\half$ this is at most $\sqrt2-1$, and for $a<\half$ at most $\half$. Since $A>0$ is needed, we obtain
\begin{equation}\label{A}
 A\le\max\bigl(m-2(\sqrt2-1)c,\ \half(m-\tfrac34c)\bigr).
\end{equation}
Here one can replace $a$ by 1 or $\half$ in the respective upper bounds because the bracket must be positive. This excludes $m\le0$ and $c\ge\frac43m$. Together with $A>k\ge m+\half-c$ it also excludes $c\le1$.

It remains to compare. In $\mathfrak h$ keep $h(t)$ and $A$ fixed. Then
\[
 \frac{\partial}{\partial P}\Bigl(Pt-\frac{(P+A)^2t}{t+P}\Bigr)=\frac{t(t-A)^2}{(t+P)^2}\ge0 ,
\]
and the kinetic term also increases with $P$. For $A\ge0$ the form decreases with $A$. So on every remaining candidate the form is bounded below by the form with $\ell=m$ and
\begin{equation}\label{c1}
 P=\tfrac83c,\qquad L=P+\max\bigl(0,\,m-0.8284\,c,\,\half(m-\tfrac34c)\bigr),\qquad 1\le c\le\tfrac43m .
\end{equation}
The spin and the charge have disappeared.

\subsection{Case II: \texorpdfstring{$am\le B\le\ell+\half$}{am <= B <= l+1/2}}
Now $\omega_0=0$, $L_0=B$ and $k_0=\ell+\half$, so closure requires $|B|\le\ell+\half$. The lower bound is automatic from $B\ge am\ge-|m|$. For fixed $a$, $c$ and $h(x)$ the form \eqref{qx} is a concave function of $B$, because $P^2$ is affine in $B$ and $L^2$ is convex. So it is enough to prove positivity for $B=am$ and $B=M:=\ell+\half$. The first value belongs to Case I. For $B=M$,
\[
 L^2-P^2=M^2+4c(m-c),\qquad V(x)=\frac{L^2x^2}{1+x}-(L^2-P^2)x ,
\]
and $L=2c/a+M\ge2c+M$. So for given $c$ the form is smallest at $a=1$. This is a comparison only, since a nonzero $qQ$ at $Q=0$ is not a field on a hole. With $d=M-m$ the comparison form has
\begin{equation}\label{c2}
 L=2c+M,\qquad P=2\sqrt{c(2c+d)} .
\end{equation}
Here \eqref{need} and $k\ge M-c$ imply $3c>P$, hence $c>4d$. They also imply $L>P$, hence $4c(c-m)<M^2$. Suppose that $d\ge m/3$. Then $4d>m/2$, so $4c(c-m)$ increases for $c\ge4d$, and
\[
 0<(m+d)^2-16d(4d-m)=-(3d-m)(21d+m).
\]
This is impossible, because $3d-m\ge0$ and $21d+m>0$. So $d<m/3$. For $m\le0$ we have $d\ge2|m|+\half$, so these channels are excluded. For $m\ge1$ the inequality $4c(c-m)<(m+d)^2<\frac{16}9m^2$ gives $c<\frac43m$. So only finitely many $\ell$ remain for each $m$. For $m=17$ these are $17\le\ell\le22$.

\subsection{From points to intervals}
On both curves $P(c)$ is concave and $L(c)$ is convex and positive. In $\mathfrak h$ the kinetic term and $Pt$ are affine in $P$, and $-L^2t/(t+P)$ is jointly concave in $(L,P)$. The form increases with $P$ and decreases with $L>0$. So on an interval $[c_0,c_1]$, holding $h(t)$ fixed throughout, apart from $k^2$ it is bounded below by the chord of its values at the ends. For $\ell=m$ the function $k^2-c^2$ is a lowest eigenvalue of operators that depend on $c$ in a concave way, so it is concave, and $k^2$ is at least its chord minus $(c_1-c_0)^2/4$. For $\ell>m$ the derivative of $k^2+2mc$ lies in $[0,2c_1]$, so $k^2$ is at least its chord minus $c_1(c_1-c_0)/2$. Hence the form is positive on the interval if it is positive at both ends after this allowance has been subtracted from $k^2$.

\subsection{Positivity at one point}
Let $\kappa^2$ be the lowered value of $k^2$ and $V_0=\kappa^2-\frac14$. If $\kappa^2>0$ and $L<P+\kappa$, the form is positive by \eqref{need}. Otherwise put $\zeta=x/(1+x)$. Then \eqref{qx} is
\begin{equation}\label{zeta}
 \int_0^1\Bigl(\zeta|h'|^2+\frac{V_0-C\zeta+L^2\zeta^2}{(1-\zeta)^3}|h|^2\Bigr)\dd\zeta,\qquad C=V_0+L^2-P^2 .
\end{equation}
Suppose a polynomial $p$ is positive on $[0,1]$ and $-(1-\zeta)^3(\zeta p')'+(V_0-C\zeta+L^2\zeta^2)p>0$ on $(0,1)$. Write $h=pv$ and integrate by parts, first for $h$ that vanish near $\zeta=1$. These are dense in the form domain. The form becomes $\int\zeta p^2|v'|^2$ plus a positive term, so it is positive. We take $p=\sum_{i\le n}d_i\zeta^i$, $d_0=1$, with
\begin{equation}\label{rec}
 (i+1)^2d_{i+1}=(V_0+3i^2)d_i-\bigl(C+3(i-1)^2\bigr)d_{i-1}+\bigl(L^2+(i-2)^2\bigr)d_{i-2} .
\end{equation}
Then all coefficients of the left side up to degree $n-1$ cancel, and what remains is $\zeta^n(U+W\zeta+Y\zeta^2)$ with $U=(n+1)^2d_{n+1}$, $W=-(C+3n^2)d_n+(L^2+(n-1)^2)d_{n-1}$ and $Y=(L^2+n^2)d_n$. It is positive if $U$, $U+\half W$ and $U+W+Y$ are positive. Positivity of $p$ is checked with its Bernstein coefficients. The residual is exact for the finite polynomial. The omitted series is never used.

\subsection{The computation}
The program \texttt{exclude.py} starts with $1\le c\le\max(\frac43m,\frac43)$ for \eqref{c1}, and for \eqref{c2} with every $\ell\ge m$ such that $d<m/3$. It bisects until the test succeeds at both ends. For the angular check put $b_j=(j^2-m^2)/(4j^2-1)$. In the parity block starting at $j=m+((\ell-m)\bmod 2)$, multiplication by $u$ in the full basis has adjacent couplings $\sqrt{b_{j+1}}$. The diagonal and squared off-diagonal in steps of two are
\[
 D_j=(j+\half)^2-2mc+c^2(1-b_j-b_{j+1}),\qquad O_j=c^4b_{j+1}b_{j+2}.
\]
Parity and index follow from the zero-frequency basis by simplicity. For a proposed lower bound $e$, start with $D_j-e$ and iterate the pivots $p_{j+2}=D_{j+2}-e-O_j/p_j$. The program verifies that among 40 pivots at most $\lfloor(\ell-m)/2\rfloor$ are negative, the last exceeds $c^2/4$ and the next $(j+\half)^2-2mc-e$ exceeds $c^2/2$. Since $b_j<1/4$ for $m\ge1$, all subsequent pivots exceed $c^2/4$. Inertia on the finite sections and form density of the angular basis give $k^2\ge e$. All inequalities are checked in ball arithmetic with 300 bits. For $1\le m\le17$ it needs 480 intervals including parents, 327 tests of the first kind and 255 polynomials of degree at most 93. This proves Theorem~\ref{thm:main}(a). ChatGPT's program \texttt{gpt/exclude.py} proves the same inequalities with the weaker constant $\frac52$ instead of $\frac83$ in \eqref{c1}, other angular bounds and other subdivisions, at 384 bits in the supplied replay.

The exclusion fails for $m=18$, as it must. For $m=\ell=17$ on the curve \eqref{c2} the margin is small. In the normalization of \eqref{H} the lowest level stays above $0.0691$ for $1\le c\le\frac{68}3$, and a trial function at $c=10.138$ shows that it goes below $0.0692$.\qed

\section{Pairs from eighteen on}\label{sec:eighteen}
\subsection{Proof of Theorem~\ref{thm:main}(b)}
Let $\ell=m$, $a=\frac{1999}{2000}$ and $B=m+\frac9{20}$. Then $B>am$, so $\omega_0=0$, and $B<m+\half=k_0$. So the channel is closed. Take $\omega=\frac35m$. In \eqref{ang} the trial function $(1-u^2)^{m/2}$ gives
\[
 k^2-\tfrac14\le(m-c)^2+m-\frac{c^2}{2m+3} .
\]
In \eqref{zeta} take $h=\zeta^4(1-\zeta)^{17}$. Relative to $\int|h|^2\dd x$ the averages of the kinetic term, of $x$ and of $x/(1+x)$ are $\frac{17}2$, $\frac9{32}$ and $\frac3{14}$. The Rayleigh principle therefore bounds $E_0$ above by
\[
 q_m=\frac{17}2+\frac{9P^2}{32}-\frac{3L^2}{14}+(m-c)^2+m-\frac{c^2}{2m+3} .
\]
With $v=m-18$ one finds
\[
 -5.6\cdot10^9(2m+3)\,q_m=750065858\,v^3+33792639623\,v^2+377982012452\,v+87174070140 ,
\]
which is positive for $v\ge0$. So $E_0<0$ at $\omega=\frac35m$. Near $\omega_0$ and for large $\omega$ it is positive by Proposition~\ref{prop:oc}(ii). So $E_0$ has at least two zeros.\qed

At $m=18$ we have $q_{18}\simeq-0.39915$, and at $m=17$ the same expression is positive.

\subsection{Proof of Theorem~\ref{thm:main}(c)}
Let $m=18$ and $X=\omega/18$. The program \texttt{count18.py} checks the following four statements.
\begin{enumerate}[label=(\roman*)]
\item $E_0>0$ for $0<X\le0.452$ and for $0.751\le X\le1.4$, by the method of Section~\ref{sec:seventeen} with 16 intervals. At the endpoint $X=0$ of the chord we take the fixed-$t$ limiting form with kinetic weight $t^2$ and potential $k^2-\tfrac14-L^2$. Its lowered version is positive by Hardy. No rescaling by $P=0$ is used. For $X\ge1.4$ we have $L<P$, since $B^2+4c(m-c)$ is already negative and decreasing.
\item $E_0>0.30$ at $X=0.430$ and at $X=0.775$.
\item $E_0<0$ for $0.453\le X\le0.750$. On each of 13 intervals one pair of trial functions is used, a polynomial of degree 11 times $(1-\zeta)^{18}$ and a polynomial of degree 3 in $u^2$ times $(1-u^2)^{9}$, both with rational coefficients. For fixed trials in $\zeta$ and $u$ the quotient is a convex quadratic in $X$ since $x>x/(1+x)$ and the angular quadratic coefficient is nonnegative, so its sign at the two ends is enough. This part is exact rational arithmetic.
\item $E_1>0$ for $0.452\le X\le0.751$.
\end{enumerate}
For (iv) write the numerator in \eqref{zeta} as $L^2[(\zeta-u_0)^2-s^2]$. It is negative only for $|\zeta-u_0|<s$, and here $0<u_0-s$ and $u_0+s<1$. If $h(u_0)=0$, then $|h(\zeta)|^2\le|\ln(\zeta/u_0)|$ times the kinetic energy between $u_0$ and the end on the same side. Since $|\ln(\zeta/u_0)|\le|\zeta-u_0|/(u_0-s)$, the negative part of the form is on each side at most
\begin{equation}\label{second}
 \frac{L^2}{(u_0-s)(1-u_0-s)^3}\int_0^s\xi(s^2-\xi^2)\dd\xi=\frac{L^2s^4}{4(u_0-s)(1-u_0-s)^3}
\end{equation}
times that kinetic energy. The program verifies that \eqref{second} is less than 1. So the form is positive on a subspace of codimension one, and at most one level is not positive.

By (i), (iii) and (iv) all silent frequencies lie in the two windows, they are zeros of $E_0$, and there is at least one in each. To see that there is only one, observe that $E_0-c^2$ is concave in $c=18aX$. Indeed $L$ is positive affine and $P$ concave because $B>am$. With $h(t)$ fixed the chord argument applies, and the infimum over normalized $h$ preserves concavity. Let $E_0$ vanish at a point of the left window, at distance $b$ in the variable $c$ from the point where $X=0.430$. The secant between these points and concavity give a slope $\mathrm dE_0/\mathrm dc\le-0.30/b+b$. This is negative because $b^2<0.172$. So $E_0$ decreases strictly at each zero in the left window, and there is only one. In the right window the same argument with $X=0.775$ and $b^2<0.203$ shows that $E_0$ increases strictly at each zero.\qed

Two further programs check the signs of $\delta$ at $X=0.452$, $0.453$, $0.750$ and $0.751$ directly from \eqref{rad} in ball arithmetic. They use Proposition~\ref{prop:one} and not the transform. The signs in our convention are $-,+,+,-$. Appendix~\ref{ap:sign} refines these tests.

\subsection{More pairs for higher patterns}
One negative level gives two silent frequencies, and $N$ negative levels at one frequency give at least $2N$, because different levels never vanish together. For the channels of Theorem~\ref{thm:main}(b) at $\omega=\frac35m$, elimination with integer matrices on explicit trial spaces gives the following lower bounds for the number of silent frequencies.
\begin{center}\small
\begin{tabular}{@{}lcccccc@{}}\toprule
$m$ & 18 & 40 & 80 & 160 & 320 & 640\\\midrule
at least & 2 & 4 & 8 & 16 & 32 & 66\\\bottomrule
\end{tabular}
\end{center}
For reproducibility, \texttt{gpt/integers.py} uses the angular trial $(1-u^2)^{d/2}$ with $d=4m/5$, and radial trials $\zeta^i(1-\zeta)^s$ with $s=\max(12,\lfloor 2m/3\rfloor)$. Take $\max(10,\lfloor m/6\rfloor)$ consecutive indices starting at $\max(1,\lfloor m/8\rfloor)$. Beta integrals give rational matrix elements. After clearing denominators, signs of successive leading-minor ratios give the negative inertia. These are lower bounds only.

\section{Why eighteen?}\label{sec:why}
The number comes from a competition between a depth and a cost. Consider the comparison curve \eqref{c2} with $\ell=m$ and write $\xi=\omega/m=c/m$. We first give a local harmonic approximation for fixed $0<\xi<1$ away from the ends. For large $m$ we have $L\approx(1+2\xi)m$, $P\approx2\sqrt2\,\xi m$ and $k\approx(1-\xi)m$. At the bottom of the well the potential in \eqref{qx} is, to leading order, $-m^2\Delta(\xi)$ with
\[
 \Delta(\xi)=(1-\beta\xi)^2-(1-\xi)^2,\qquad \beta=2(\sqrt2-1)=0.828\ldots
\]
The well is shallow because $\beta$ is close to 1. The half step in $B=m+\half$ makes it a little deeper. To first order it adds $\half-\frac14\sqrt2$ to $L-P$, hence $m\,\eta(\xi)$ with $\eta=(1-\frac1{\sqrt2})(1-\beta\xi)$ to the depth. Confinement costs energy in both directions. Expand \eqref{ang} about the equator and \eqref{qx} about the minimum at $1+x=L/P$. The two harmonic oscillators have the ground energies
\[
 \sqrt{m^2-c^2}=m\sqrt{1-\xi^2}\qquad\text{and}\qquad\sqrt{P(L-P)}=m\sqrt{2\sqrt2\,\xi(1-\beta\xi)}+O(1) .
\]
Indeed, at the radial minimum $x_0=L/P-1$ the product of the kinetic coefficient $x_0(1+x_0)$ and half the potential curvature $P^3/L$ is $P(L-P)$. Let $\Gamma(\xi)$ be the sum of the two leading coefficients after division by $m$. The approximation predicts a negative level when $m^2\Delta+m\eta>m\Gamma$. So the break-even point is
\begin{equation}\label{est}
 m_{\rm osc}=\min_{0<\xi<1}\frac{\Gamma(\xi)-\eta(\xi)}{\Delta(\xi)}\simeq16.96\qquad\text{at }\xi=0.589,\text{ where }\Delta=0.0933,\ \Gamma-\eta=1.582 .
\end{equation}
This keeps the terms of orders $m^2$ and $m$ in the local expansion. After centering at a minimum and rescaling distances by $m^{-1/2}$, the first odd corrections have zero expectation in the oscillator ground state. Without the half step the result would be $18.5$. Order-one corrections can move the estimated crossing enough to change the first integer. The oscillator argument alone cannot decide the question.

\begin{proposition}[Comparison transition]\label{prop:comparison}
Continue the lowest angular mode on \eqref{c2} with $\ell=m$ to real $17\le m\le17.05$. Put $G(m)=\min_{2\le c\le23} E_0(m,c)$ on this curve. Then $G$ changes sign exactly once, from positive to negative, at
\begin{equation}\label{mstar}
 17.04375<m_*<17.04376 .
\end{equation}
\end{proposition}
\begin{proof}
The continuation uses the Friedrichs angular form with real $m$ in \eqref{ang}. At $c=0$, factoring out $(1-u^2)^{m/2}$ leaves the Gegenbauer polynomials of parameter $m+\half$. Their three-term recurrence gives the same $b_j$ for $j=m,m+1,\ldots$ and $k(0)=m+\half$. Thus the Case II necessary bounds $2<c<4m/3$ still hold for a nonpositive level. The interval in $G$ contains every candidate and avoids the singular endpoint $c=0$.

For a normalized angular trial put $J=\int_{-1}^1 |S|^2/(1-u^2)\dd u$. In the angular infimum we can discard $J>3$ uniformly. Indeed a minimizing trial satisfies
\[
 m^2 J\le k^2-\tfrac14+2mc\le m^2+m+c^2<3m^2
\]
by the trial of Section~\ref{sec:eighteen}. At fixed $c$ and $S$ the coefficient of $m^2$ in the angular form is $J$. For fixed radial trial in \eqref{qx}, $P^2=4c(2c+\half)$ is independent of $m$, and $-L^2x/(1+x)$ is concave in $m$. Taking the infimum over both normalized trials and $c$ proves that $G(m)-3m^2$ is concave. Continuity follows also from the common form domains on this compact rectangle.

The ball calculation \texttt{gpt/comparison.py} uses the chord test in $c$ with 47 terminal intervals at $m=17$ and 40 at $m=17.04375$. It gives
\[
 G(17)>0.0691634,\qquad G(17.04375)>0.
\]
At $m=17.04376$, $c=10.159$, a trial in $\zeta^i(1-\zeta)^{18}$, $0\le i<14$, gives $E_0<-9.28\cdot10^{-6}$. The angular brackets use the backward pivots of Appendix~\ref{ap:sign} with 40 rows. All sign tests use 544-bit balls. At any zero $17+b$ the right slope of $G$ is at most $-0.0691634/b+3b<0$. More directly, for $0<h\le0.05-b$ the secant to $17+b+h$ has slope at most $-0.0691634/b+3(b+h)<0$. Hence no second zero is possible.
\end{proof}
The program \texttt{second.py} proves the three inequalities again without angular matrices and without the polynomial test (Appendix~\ref{ap:sign}).

The number $m_*$ belongs to the auxiliary curve $a=1$, $B=m+\half$. There $Q=0$ and a nonzero $qQ$ cannot be realized by a finite field charge. This crossing quantifies the comparison, while the physical integer result follows from Sections~\ref{sec:seventeen} and~\ref{sec:eighteen}.

\begin{table}[!ht]
\centering\small
\begin{tabular}{@{}lccccccc@{}}\toprule
$m$ & 14 & 15 & 16 & 17 & 18 & 19 & 20\\\midrule
dip & $3.9234$ & $2.8357$ & $1.5495$ & $0.0692$ & $-1.6031$ & $-3.4658$ & $-5.5184$\\
at $\omega/m$ & 0.6308 & 0.6145 & 0.6039 & 0.5963 & 0.5907 & 0.5862 & 0.5827\\\bottomrule
\end{tabular}
\caption{Lowest level of \eqref{H} at the bottom of its dip along the comparison curve \eqref{c2} with $\ell=m$, which corresponds to $a=1$ and $B=m+\half$. On this curve the level also tends to zero from above as $\omega\to0$. For the upper limit use the expanding-interval test of Proposition~\ref{prop:oc} with $k_0^2=L_0^2$. Numerical values.}
\label{tab:corner}
\end{table}

\section{Numerical illustration}\label{sec:num}
For $m=\ell=18$, $a=0.9995$ and $qQ=-18.45$ let $X=\omega/18$. The two frequencies of Theorem~\ref{thm:main}(c) satisfy
\begin{equation}\label{two}
\begin{aligned}
 0.452312227089509802383 &< X_1 < 0.452312227089509802384,\\
 0.750199799497308153262 &< X_2 < 0.750199799497308153263 .
\end{aligned}
\end{equation}
Appendix~\ref{ap:sign} certifies opposite signs at the exact decimal endpoints. Section~\ref{sec:eighteen} gives uniqueness. The positive choice of hole charge is $Q=\sqrt{1-a^2}\simeq0.03162$.

Two numerical computations agree to 20 decimal places after rounding. One locates zeros of the ground level with polynomial trials, the other zeros of $\delta$ by complex integration. They share an angular solver. Separately, expanding the radial problem in Laguerre functions and diagonalizing the angular matrix independently reproduces the plotted levels. Figure~\ref{fig:one} distinguishes flux samples from zeros. At $X=0.452$ the computed flux fraction is about $3.43\cdot10^{-182}$, and at $0.750$ about $4.24\cdot10^{-251}$. At $0.452$ the real part used in $\delta$ is roughly $2\cdot10^{-25}$ times the imaginary part. We compare runs at 110 and 150 decimal digits for the samples. The interval tests use a different normalization and do not rely on these tiny flux values.

\begin{figure}[!ht]
\centering\includegraphics[width=\textwidth]{figures/fig1_eighteen.pdf}
\caption{(a) Ground levels on the $m=17$ comparison curve (dashed) and the physical $m=18$ channel (solid). Circles mark \eqref{two}. (b) Numerical samples for $m=18$. At the two vertical lines the exact log fraction diverges to $-\infty$. (c) Dip values on the comparison curve of Table~\ref{tab:corner}.}
\label{fig:one}
\end{figure}

\section{Relation to earlier work}\label{sec:prior}
We make no claim of priority.

\emph{Inversion.} Couch and Torrence \cite{CT} found the inversion symmetry of the extremal Reissner--Nordstr\"om metric and a version that depends on the mode for the radial equation on extremal Kerr--Newman holes. Cveti\v c, Pope and Saha \cite{CPS} studied generalizations for rotating extremal holes in supergravity. Charalambous, Donnay and Lupsasca \cite[(4.1)--(4.6), (4.10)--(4.17)]{CDL} identify the momentum ratio $k_+/k_\infty=K/[(1+a^2)\omega]$ in the charged scalar inversion. Their radial scale squared is thus $K/\omega$ in our units. The ratio fixes the sign of the horizon flux factor, but the reflection still depends on the solution. Proposition~\ref{prop:one} evaluates it by pairing conjugation with inversion and computing the Wronskian on the fixed semicircle. We use their inversion, without claiming it as a new symmetry.

\emph{Transform.} Integral transforms of the radial equation go back to Whiting's proof of mode stability \cite{W}. Teixeira da Costa \cite{TdC} constructed an extremal Kerr transform and used Fourier analysis in the proof of injectivity. Mode stability there concerns outgoing radiation at infinity with an ingoing horizon condition. Here we impose incoming radiation at infinity and prove a two-way equivalence with a self-adjoint problem for a charged scalar.

\emph{Total transmission.} For work on complex total-transmission frequencies see \cite{ZJWC}. Benone and Crispino \cite{BC} study charged scalar scattering on Kerr--Newman holes. In the comparisons above we found no threshold for real zeros in closed channels of the massless charged problem.

\emph{Companion papers.} The necessary condition of \cite{T} and the accumulation results of \cite{D} concern distinct horizons. The fixed-field cold sequences in \cite{D} vary the black hole and assume positive field mass. Here a single extremal background and massless field are fixed while the frequency varies. No passage between these results by a singular limit is assumed.

\section{Open questions}
Can a level have more than one negative interval? Can a level touch zero without crossing it? If every level has at most one negative interval and there are no extra contacts, nesting of these intervals gives twice the maximum negative count as the number of distinct silent frequencies. Is there a corresponding self-adjoint test for electromagnetic or gravitational waves? Is there a proof of Theorem~\ref{thm:main}(a) without a computer? The margin of $0.07$ at $m=17$ suggests that it would be delicate.

\appendix
\section{Direct enclosures of the two frequencies}\label{ap:sign}
Here are the details for \texttt{gpt/refine.py}. All four inputs in \eqref{two} are read as decimal balls at 1024 bits. Write $z=-\e^s$ with $\log z=s-\ii\pi$ and $Y(s)=y_\infty(z)$. Then $Y'=Dy_\infty$ and
\[
 Y''+q(s)Y=0,\qquad q(s)=(P\cosh s-L)^2-k^2 .
\]
At $s=0$ the point $z=-1$ is taken from below, so $\re(\bar Y Y')$ has the sign of $\delta$.

\paragraph{Initial cone.}
For $s=v+\ii\pi/2$, $v\ge T=17/8$, we have $z=-\ii\e^v$. The solution and its derivative decay by Lemma~\ref{lem:lower}. Here $Y''=W Y$ with
\[
 W=k^2+P^2\sinh^2v-L^2+2\ii LP\sinh v .
\]
Both parts of $W$ are positive, as verified at $T$ and then by monotonicity. Integrating against $\bar Y$ expresses $-\bar Y Y'$ at the start as $\int_T^\infty(|Y'|^2+W|Y|^2)\dd v$. Thus $Y$ is nonzero there. After division by its initial value the data are $(1,-u-\ii w)$ with $u,w>0$. This normalization preserves the final sign.

\paragraph{Propagation.}
Transport the columns $(1,0)$ and $(0,1)$ from $T+\ii\pi/2$ to $T$ in 26 steps, then to 0 in 34 steps, each of modulus at most $1/16$. In a disk of radius $1/4$ about any center we have
\[
 |q|\le (P\cosh(T+1/4)+L)^2+k^2<256^2.
\]
For the scaled solution $(Y,Y'/256)$ the system matrix has induced 1-norm at most 256. Its norm growth on a radius is therefore at most $\e^{64}$. Use coefficients $y_j,q_j$ about the current center, with
$(j+2)(j+1)y_{j+2}=-\sum_{i=0}^j q_i y_{j-i}$.
The code evaluates the degree-$N$ series for $Y$ and its degree-$(N-1)$ derivative, $N=365$. Cauchy's bound on each scaled component gives a common omitted-tail allowance
\[
 (|y_0|+|y_1|/256)\,\e^{64}\,4^{1-N}/3 .
\]
Indeed the ratio of step to radius is at most $1/4$ and the derivative component begins omitting at index $N$. The allowance is restored to the original scale before the next step.

\paragraph{Sign test.}
Write $(A,B)$ and $(C,D)$ for the transported columns. The four coefficients of $\re(\bar Y Y')$ in $1,u^2+w^2,u,w$ are
\[
 \re(\bar A B),\quad\re(\bar C D),\quad-\re(\bar A D+\bar C B),\quad\im(\bar A D-\bar C B).
\]
All have the same strict sign at each tested endpoint. The signs in order are $-,+,+,-$. This avoids the need to truncate incoming asymptotic data at finite radius.

\paragraph{Angular enclosure.}
In the even block of Section~\ref{sec:seventeen} retain $N_a=90$ rows. For test value $e$, the omitted tail minus $e$ is bounded below by $d=(m+2N_a+\half)^2-2mc-e>0$ since the angular $c^2$ term is nonnegative. Thus its Schur correction to the last diagonal is at most $O_{m+2N_a-2}/d$. For the lower endpoint subtract this full correction and verify positive backward pivots. For the upper endpoint omit the tail and check a negative last pivot in backward elimination with all preceding ones positive. These certify the bracket by the form bound and a finite trial, respectively. Only the proposal uses floating-point or Newton approximations. The same argument applies to the 40-row comparison check in Section~\ref{sec:why}.

\paragraph{A second route.}
The program \texttt{second.py} proves \eqref{two} and the inequalities of Proposition~\ref{prop:comparison} by a method that shares neither part with the one above. For the angular equation put $S=(1-u^2)^{m/2}T$ and $v=1-u$. The solution that is regular at the pole is $T=\sum t_nv^n$ with $t_0=1$ and
\[
 2(n+1)(n+m+1)\,t_{n+1}=\bigl[n(n-1)+2(m+1)n-g\bigr]t_n+2c^2t_{n-1}-c^2t_{n-2},
\]
where $g=k^2-\tfrac14-m(m+1)+2mc$. The series converges for $|v|<2$, and $m$ may be any positive real number. An even eigenvalue is a zero of $T'(1)$, the derivative at the equator. A sign change encloses it. The bound \eqref{lip} for the next even level, or the absence of zeros of $T$, shows that it is the lowest one. For the radial part we use \eqref{H} and not \eqref{rad}. Let $h$ solve $\cH h=0$ with $h(0)=1$, regular at 0. If $h$ has a zero, then $h$ cut off there has form value zero and is no eigenfunction, so $E_0<0$. If $h$ is positive up to a point where $h'>0$, and the potential is positive and increasing from there on, then $h$ stays positive and grows. In this case $E_0>0$. Taylor steps with a geometric tail bound from the recurrence decide between the two cases in ball arithmetic. At the four endpoints in \eqref{two} the signs of $E_0$ are $+,-,-,+$, as Section~\ref{sec:eighteen} requires. For Proposition~\ref{prop:comparison} the same test replaces the polynomial in the chord argument.

\end{document}